\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newsavebox{\statementbox}
\newenvironment{resultbox}{\par\nopagebreak\addvspace{6pt}\noindent
\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{.4pt}%
\begin{lrbox}{\statementbox}\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}\begin{theorem}}%
{\end{theorem}\end{minipage}\end{lrbox}\fbox{\usebox{\statementbox}}\par\smallskip}

\newcommand{\EE}{\mathbb E}

\newcommand{\fp}{\operatorname{fp}}
\newcommand{\Tr}{\operatorname{Tr}}
\allowdisplaybreaks

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\G}{\mathcal G}
\newcommand{\RR}{\mathcal R}
\newcommand{\M}{\mathcal M}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\supp}{\operatorname{supp}}
\title{Individual eigenvalues of Cauchy matrices\\at the birth of a second band}
\author{Sultan Zhanakhmetov\\\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{31 December 2026 \quad$\cdot$\quad Research draft 38, version 11}
\begin{document}\maketitle
\begin{abstract}
We study the effect of splitting the equilibrium support on a single ordered eigenvalue of a weighted Cauchy matrix. On a regular multiband interval the correction to the exponential law is determined by a zero of a theta series. We give an analytic grid for which a second band appears and the correction oscillates. The occupation mechanism is familiar from the birth of a cut in random matrix theory. At the transition we retain the exact Gaussian normalization of each integer filling. The resulting relative estimate is uniform along every sequence of sublinear occupations as the total hole fraction approaches its critical value. It gives a finite-occupation law and matches the theta formula even when the phase approaches a half-integer. We also distinguish the eigenvalue from the ratio of two consecutive sums of minors.
\end{abstract}

\section{What changes when a band splits?}
Consider a quadrature for the integral kernel $1/(x+y)$ on a positive interval. Can a smooth change in the distribution of the nodes leave a persistent oscillation in an exponentially small eigenvalue? We give an example where it does. We also follow the oscillation down to the point where one of the two intervals carrying the equilibrium measure disappears.

Let $z$ be real analytic on $[0,1]$, with $z(0)>0$ and $z'>0$ throughout. Put
\[
 s_l=(l+1/2)/n,\quad x_l=z(s_l),\quad d_l=z'(s_l)/n,\qquad
 K_n=\left(\frac{\sqrt{d_l d_m}}{x_l+x_m}\right)_{0\le l,m<n}.
\]
Write $\lambda_1\ge\cdots\ge\lambda_n>0$. Our error criterion is
$\log(\lambda_k/\widehat\lambda_k)=o(1)$. A bounded error in this logarithm could hide the entire effect studied here.

In the one-band regime the approximation is $2\pi e^{-nS(q)}$, with $q=(k-1/2)/n$. The action $S$ is obtained by optimizing a continuous energy. To see what this optimization leaves out, consider the principal minors of the inverse matrix. Their indices are the nodes omitted from complementary minors of $K_n$. We call them holes. If the equilibrium holes occupy two intervals, their preferred number on the left need not be an integer. Nearby integers give different contributions. Adding these contributions produces a theta function in the coefficients of a determinant. Locating a zero of that determinant is a further step.

At the birth of the second band, even one extra hole can change the dominant term. The curvature for redistributing charge diverges and the minimum of the theta function tends to zero. We keep the Gaussian integral for the small band exact, including its factorials. The main estimate compares positive sums with relative error before any alternating series is formed.

\paragraph{Why the formula changes.}
A hole is a node left out of a principal minor. Once the total number of holes is fixed, we can still move some of them between two intervals. If the continuous optimum assigns $H$ holes to the left interval, the determinant must sum over integers $m$ near $H$. In a regular two-band configuration the energy loss is quadratic to leading order. Summing the resulting weights gives a theta series whose phase records the fractional part of $H$. Shifting the degree of the minor also shifts this phase. This is why the ratio of consecutive coefficients can miss the ordered eigenvalue.

Near the birth point the left interval shrinks. Its curvature in the filling variable grows, so two neighboring integers can compete even when both weights are very small. Rescaling the new interval about its maximum gives a Gaussian integral of dimension $m$. Keeping that integral exact produces $\G(m)$, including the case $m=0$. We first estimate each positive sector relative to its own size. Only then do we combine sectors and select the zero with the prescribed index.

\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Left interval & Description of the occupation sum\\\midrule
Absent, away from contact & Right band alone\\
A bounded number of holes & Exact Gaussian integral for each integer $m$\\
$m\to\infty$, $m=o(n)$ near contact & Full constrained energy with $\G(m)$\\
Two regular bands & Quadratic expansion and a theta series\\\bottomrule
\end{tabular}
\end{center}

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{levels.pdf}
\caption{The grid in Section~\ref{geo}, $n=180$. Left, the residual after removing the action and $\log(2\pi)$, with the prediction from equilibrium. Right, the remaining log error after selecting the zero. The vertical scales differ. The sampled interval is exploratory, outside the small interval certified below.}
\end{figure}

\paragraph{Context.}
The one-interval analysis in \cite{middle,full} and the indexed zero selection in \cite{model} motivate the two parts of our proof. Here the smooth interaction $-\log(x+y)$ contributes even on the diagonal. We derive the required fixed-filling estimate directly. For background on discrete ensembles, transport and multicut expansions see \cite{BKMM,BGG,Sh,BFG,BGunit,BGK}. 
Eynard's matrix-model calculation \cite[eqs.~(5.154)--(5.163)]{Eynard} already gives the structure of the finite-occupation weights at the birth of a cut. Mari\~no, Schiappa and Weiss \cite{MSW} isolate the Gaussian contribution and relate the sum over fillings to theta functions. The logarithmic scale for the size of the emerging interval also occurs in the equilibrium analysis of Mart\'inez-Finkelshtein, Orive and Rakhmanov \cite[Thm.~9]{MOR}.

Rigorous local results include \cite{Claeys,BL,Mo}. Bertola, Lee and Mo \cite{BLM} treat a growing population of order $O(n^{1-\epsilon})$ under a tuned perturbation. Fahs and Krasovsky \cite{FK1,FK2} study a related transition for sine-kernel determinants. Here Theorem~\ref{smallthm} estimates a ratio of positive sectors for a deterministic Cauchy matrix with relative error $o(1)$ whenever $M/n\to d_c$ and $m=o(n)$. This includes sequences such as $m=\lfloor n/\log n\rfloor$. Theorem~\ref{transition} carries this estimate to the specified eigenvalue even at a tie between neighboring fillings.

\paragraph{Guide to the notation.}
We use the direct convention of \cite{model} throughout, including when coefficients are computed using the inverse.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Symbol & Meaning\\\midrule
$q,\ d=1-q,\ j=n-k$ & level fraction, hole fraction, complementary index\\
$i,\ \delta=i+1/2$ & shift from $k$, centered shift\\
$M=j-i,\ d_M=M/n$ & total holes in the shifted coefficient, $d_M=d-\delta/n$\\
$h_*(q),\ p=h_*'(q)$ & independent hole masses and derivative in $q$\\
$P(d,h),D_*(d)$ & constrained and optimized energy values\\
$S,a,C$ & action, level curvature, filling curvature\\
$H=nh_*(q),\ u=H\bmod\Z^{r-1}$ & continuous occupation and phase\\
$\G(m),\ \mathcal A_n$ & Gaussian normalization, common coefficient factor\\
$E_c,\kappa_c,\ t=n(d-d_c)$ & potential drop, birth constant, scaled distance\\
\bottomrule\end{tabular}
\end{center}

\section{The regular eigenvalue law}
We first keep all occupied intervals of positive length. The constrained energy determines the exponential scale, while its second derivatives govern changes of the integer occupations. The final step in the formula specifies which zero corresponds to the index $k$.

Let $X=z([0,1])$, $g=(z^{-1})'$ and define
\[
 G(x,y)=\log\frac{x+y}{|x-y|},\quad V=2G(g\,dx),\quad I(\eta)=G[\eta,\eta].
\]
A kernel applied to a measure denotes its potential. Square brackets denote double integration. In disjoint closed windows $U_\alpha\Subset X^\circ$, $\alpha=1,\ldots,r$, maximize
\[
 D(\mathbf t)=\max\{\eta(V)-I(\eta):\eta\ge0,\ \supp\eta\subset\cup U_\alpha,\
 \eta(U_\alpha)=t_\alpha\}.
\]
Put $P(d,h)=D(h_1,\ldots,h_{r-1},d-\sum h_\alpha)$ and $D_*(d)=\max_h P(d,h)$. The maximizer is $h_*(1-d)$.

\paragraph{Regularity (R).}
At the reference mass the unconstrained maximum on $X$ with that total mass has positive masses in all windows and no other support. Its effective field $V-2G\eta$ is strictly below the common level off the support. For all nearby independent masses the constrained maximum has one interval $[A_\alpha,B_\alpha]\Subset U_\alpha^\circ$ per window, with density
$\sqrt{(x-A_\alpha)(B_\alpha-x)}\,F_\alpha(x,\mathbf t)$.
The endpoints and factors vary analytically, the factors are positive up to the endpoints, and the density in the grid coordinate is strictly below one. Inside each window there is strict inequality off the band relative to its own level. All margins on compact subsets persist locally. For one constrained window we only need these local conditions for the sector estimate.

Evaluate derivatives at the optimum and put
\[
 S(q)=D_*'(d),\quad a=-D_*''(d)/2,\quad C=-P_{hh}/2,\qquad
 \theta_C(v)=\sum_{m\in\Z^{r-1}}e^{-(m-v)^TC(m-v)} .
\]
In dimension zero set $\theta=1$. For a Laurent series we select a positive zero if the winding number of its values on positively oriented circles about zero increases from $-1$ to $0$ across its radius. The nearby circles must be free of zeros.

\begin{resultbox}[Regular bands]\label{sharp}
On compact regular intervals define
\[
 T_u(w)=\sum_{i\in\Z}(-w)^i e^{-a\delta^2}\theta_C(u+p\delta),
 \qquad \delta=i+1/2.
\]
For every phase the selected zero $w_u$ exists and is simple. Uniformly in the indicated levels,
\begin{equation}\label{sharpEq}
 \lambda_k=2\pi e^{-nS(q)+f_q(u)}(1+o(1)),\qquad f_q(u)=-\log w_u .
\end{equation}
The function $f_q$ is odd and is constant precisely when $p\in\Z^{r-1}$. With more than one band every independent component lies in $(-1,0)$.
\end{resultbox}

\begin{lemma}[Curvatures]\label{curv}
The matrix $-D''/2$ is positive definite. Its quadratic form on a mass increment $v$ is $I(\chi)$, where $\chi$ is the derivative of the maximizing charge in direction $v$.
\end{lemma}
\begin{proof}
The series $G=2\sum_{j\ge0}e^{-(2j+1)|\log x-\log y|}/(2j+1)$ gives strict positivity on signed measures of finite energy by Fourier transformation. The first derivative of $D$ is the vector of levels $L_\alpha$ of $V-2G\eta$. To justify differentiation, the density derivative on each moving interval has at most inverse square root singularities. It has no endpoint atoms by change to fixed coordinates and integration by parts. For $1<s<s'<2$ it varies continuously in $L^s$ by almost everywhere convergence and a uniform $L^{s'}$ bound. Integrating this derivative in the parameter proves differentiability in $L^s$. The logarithmic potential maps this space continuously to continuous functions by H\"older's inequality. Differentiating on interior compact sets gives $-2G\chi=\partial_v L_\alpha$, hence the assertion by pairing with $\chi$.

Strict curvature gives an analytic optimizing branch by the implicit function theorem. Along increasing total mass the derivative charge has unit mass and common potential $a>0$ on the bands. Its Green potential vanishes on the imaginary axis and at infinity. The maximum principle and Hopf's lemma on both sides of each slit imply strictly positive charge density in its interior, by the jump of the normal derivative. The mass increments sum to one. Reversing the sign for differentiation in $q$ gives the assertion about $p$.
\end{proof}

\section{A relative estimate at fixed fillings}\label{sector}
At fixed occupations the quantity to estimate is positive. We replace the grid by integrals and map each interval to the same semicircle distribution. The main difficulty is the constant term in the logarithm, since an uncontrolled bounded remainder would change the relative weights of adjacent occupations.

Write $e_M$ for the elementary symmetric polynomial of degree $M$. Let $W_n(\mathbf m)$ be the portion of $e_M(K_n^{-1})$ with $m_\alpha$ indices in each window and no others, $M=\sum m_\alpha$. Define
\[
 \G(m)=e^{3m^2/4}(2\pi)^{-m/2}m^{-m^2/2}\prod_{\ell=0}^{m-1}\ell!,
 \qquad \G(0)=1 .
\]
\begin{resultbox}[Sector estimate]\label{secthm}
For $\mathbf t=\mathbf m/n$ in a sufficiently small closed neighborhood of the regular masses there is a continuous $c$ such that
\begin{equation}\label{sectorEq}
 W_n(\mathbf m)=(2\pi)^{-M}e^{n^2D(\mathbf t)+c(\mathbf t)}
 \prod_\alpha\G(m_\alpha)(1+o(1))
\end{equation}
uniformly. This includes a single constrained window. Multiplying each node weight by $e^{n(\phi-V)}$ replaces the field in $D$ and $c$ by $\phi$ if the regular data persist on common complex neighborhoods. The error is uniform on compact families of such data.
\end{resultbox}

\subsection{Removing the grid}
\paragraph{Step 1. Exact weights.}
The Cauchy determinant and complementation of principal minors give the product of squared pair ratios $((x-y)/(x+y))^2$ and the individual weights
\[
 \frac{2x_l}{d_l}\exp\left(2\sum_{b\ne l}G(x_l,x_b)\right)
 =\frac{d_l}{4\pi^2\,2x_l}
 \exp\{nV(x_l)+\mathfrak r(s_l)/n+O(n^{-3})\}.
\]
Indeed put $J(s,t)=\log((z(s)+z(t))(s-t)/(z(s)-z(t)))$.
The singular sum before doubling equals $(n-1)\log n-\log\Gamma(ns+1/2)-\log\Gamma(n(1-s)+1/2)$. Stirling's formula and midpoint summation for $J$, removing its diagonal, give
$12\mathfrak r(s)=1/s+1/(1-s)-\partial_2J(s,1)+\partial_2J(s,0)$.
The expansion is uniform inside the interval. Up to the outer endpoints an $O(\log n)$ error relative to $nV$ in the logarithm follows from the same factorials. The correction $\mathfrak r$ remains unchanged under the field perturbation in Theorem~\ref{secthm}.

\paragraph{Step 2. Concentration.}
We justify replacing the discrete sums by integrals in the presence of the other particles. Write $\phi=V$ unless a perturbation is specified. For any mixture of discrete and continuous labels the empirical measure divided by $n$ is exponentially concentrated near the maximizer $\eta$ in the weak topology. More precisely, the complement of a fixed neighborhood costs $e^{-cn^2}$. For the upper bound truncate $G$ at a fixed height, insert the diagonal at cost $O(n)$, pass to a weak limit and then remove the truncation. For the lower bound use midpoint quantiles on each band. In the grid coordinate their spacing exceeds $(1+\epsilon)/n$. Round discrete labels to the nearest nodes and integrate continuous labels over intervals of radius $\epsilon/(8n)$, decreasing $\epsilon$ if necessary. The volume and ordering cost is $O(n\log n)$ in the logarithm. By summing log distances in rank order, pairs within distance $\gamma$ cost at most $O(\gamma(1+|\log\gamma|))$ after division by $n^2$ in the limit. Uniqueness and compactness give the assertion, also after deleting one label. Thus the weight correction contributes $\exp\{\eta(\mathfrak r\circ z^{-1})+o(1)\}$ in the fully discrete sum.

\paragraph{Step 3. One coordinate at a time.}
For typical remaining labels in window $\alpha$ the conditional integral is at least $\exp(n(L_\alpha-\epsilon_1))$ by Jensen's inequality on a small interior subinterval of the band. Averaging makes the logarithm continuous in the other point. In the grid coordinate round the endpoints of the integration windows to cell boundaries. On vertical sides there is a fixed loss in the exponent per particle by upper semicontinuity and the strict loss at those endpoints. On horizontal sides at height $\pm H_0$ the increase above $L_\alpha$ is at most
$2\pi H_0(1-\epsilon_2)+O(H_0^2)$ in the limit. Indeed the singular increment integrates to at most the density bound times $\int_\R\log(1+H_0^2/t^2)\,dt=2\pi H_0$, and the analytic terms are real on the real axis. The midpoint residue kernel $-\pi\tan(\pi ns)$ has residue $1/n$. After subtracting its upper and lower limiting constants the horizontal sides gain $e^{-2\pi nH_0}$, and the vertical multipliers are bounded. The constants themselves give the real integral by contour deformation. Choose the height first, then $\epsilon_1$ and the weak neighborhood. We therefore obtain exponentially small relative error whenever the remaining empirical measure belongs to the chosen weak neighborhood. Its complement has exponentially small relative mass under both mixtures, so at most $n$ replacements preserve the estimate.

The same estimate at the window endpoints permits shrinking windows around the bands. For a discrete lower bound, a fixed interior subinterval has at least $cn$ vacant nodes by the strict density gap. Over these nodes the mean normalized loss on removing a distance cutoff $\gamma$ is $O(\gamma(1+|\log\gamma|))$ by ordering the vacant nodes by distance and summing the resulting logarithms. Applying Jensen's inequality over these vacant nodes compares one displaced label to the level in its own window. For the unrestricted sum use instead the common level, first excluding atypical measures at speed $n^2$. A single label outside all windows then costs $O(e^{-cn})$ relatively, using the endpoint bound above. This last argument only requires a strict gap outside the union, even when a band inside has zero mass.

We have reduced $W_n$ to the integral
\[
 \frac{(4\pi^2)^{-M} e^{\eta(\mathfrak r\circ z^{-1})+o(1)}}{\prod_\alpha m_\alpha!}
 \int e^{n\sum\phi(x_i)}\prod_i\frac{dx_i}{2x_i}
 \prod_{i<j}\left(\frac{x_i-x_j}{x_i+x_j}\right)^2
\]
on the labeled windows. The remaining problem is the constant term in its logarithm.

\subsection{Transport and the diagonal}
Each band has its own copy of $[-2,2]$, labelled by $\alpha$. Thus two particles with equal transported coordinates can belong to different physical intervals.
On each copy let $\sigma(du)=\sqrt{4-u^2}\,du/(2\pi)$ on $[-2,2]$, $\nu_\alpha=t_\alpha\sigma$. Transport $\nu_\alpha$ to its equilibrium band by the increasing quantile map $Y_\alpha$. At an endpoint the two tail integrals raised to the power $2/3$ have simple zeros. Thus the maps are analytic with positive derivative on a common enlargement after shrinking the windows. In their coordinates put $\Pi=n^{-1}\sum\delta_{u_i}$ with copy labels retained and $X_0=\Pi-\nu$. Define
\[
 L_0=\mathbf1_{\alpha=\beta}\log|u-v|,\quad
 L_1=-G(Y_\alpha(u),Y_\beta(v)),\quad \mathcal K=L_1-L_0 .
\]
The smooth kernel $\mathcal K$ is analytic on all pairs of enlarged intervals. Its diagonal is $\log(Y_\alpha'/(2Y_\alpha))$. This supplies the entire change of measure. With $W_0=-t_\alpha u^2/2$ and $W_1=\phi\circ Y_\alpha$, the function $W_1-W_0+2\mathcal K\nu$ is constant on each copy by the two equilibrium equations and analytic continuation. Since $X_0$ has zero mass on every copy, the exact log density ratio to the product of Gaussian Vandermonde densities is
\begin{equation}\label{transport}
 n^2\left(D(\mathbf t)+\tfrac34\sum t_\alpha^2\right)+n^2\mathcal K[X_0,X_0].
\end{equation}
Here the semicircle has second moment one and logarithmic energy $\iint\log|u-v|\,d\sigma d\sigma=-1/4$, by integrating the semicircle potential $u^2/4-1/2$.

Interpolate by adding $s n^2\mathcal K[X_0,X_0]$ to the Gaussian exponent, $0\le s\le1$. The kernel is $L_s=L_0+s\mathcal K$ and the field $W_s=W_0-2s\mathcal K\nu$ up to constants. The equilibrium inequality is unchanged. On variations neutral on every copy, $-L_s$ is strictly positive by the neutral logarithmic energy at one end and Lemma~\ref{curv} at the other.

\begin{lemma}\label{con}
For a fixed positive integer $l$ and a test $F$ that is $C^1$ on each labelled interval,
$\EE_s|X_0(F)|^l\le C_l\|F\|_{C^1}^l(\log n/n)^{l/2}$.
The boundary terms for integration by parts against bounded tests are exponentially small.
\end{lemma}
\begin{proof}
For $-L_0$ on each copy take $u=R\cos\theta$, $v=R\cos\psi$ with $R$ beyond the walls. Regularize by
\[
 \log(2/R)+2\sum_{l\ge1}\rho^l\cos(l\theta)\cos(l\psi)/l,\qquad \rho=e^{-1/n}.
\]
This is at most $-\log|u-v|+1/n$ by
$|1-\rho e^{ix}|^2=(1-\rho)^2+\rho|1-e^{ix}|^2$.
The diagonal costs $O(\log n)$ and the absolute error integrated against $\nu$ is $O(1/n)$ by integrating $\log(1+C/(n^2x^2))$. Extend $F$ with bounded Lipschitz norm. Cauchy--Schwarz on its first $n$ cosine coefficients with weights $\rho^l/l$ bounds the pairing by a constant times the square root of the regularized energy times $\|F\|_{C^1}$. The tail costs $O(n^{-1/2})\|F\|_{C^1}$ by Parseval for the derivative and bounded total variation.

For $-L_1$ keep the first $n$ terms of the series in Lemma~\ref{curv}. The diagonal costs the same and the integrated tail is $O(\sum_{l>n}l^{-2})$. The first term has Fourier transform $4/(1+\xi^2)$ in log coordinates, so $H^1$ duality controls the tests, extended across the fixed gaps and cut off outside. For the convex combination $J_s$ use the component of weight at least $1/2$. Both energies are nonnegative on the variations considered here.

Expansion about $\nu$ has nonpositive first variation. The diagonal and regularization errors cost at most $Cn\log n$ in the exponent. Jensen's inequality under independent semicircle samples gives a lower bound for the normalization with the same allowance, since the excluded diagonal pairs cost $O(n)$ in expectation and the volume and factorial terms cost $O(n\log n)$. Hence
\[
 \Pr_s\{J_s[X_0,X_0]>v^2\}\le\min(1,e^{-n^2v^2+Cn\log n}).
\]
Integration proves the moments and finitely many smooth tests give exponential concentration for weak neighborhoods. For one label at a wall, bound the interaction from above by replacing $L_s$ with $\max(L_s,-A)$ for large fixed $A$. Typical remaining labels give a strict loss compared with the conditional integral bounded below by Jensen on $\sigma$. For atypical labels the same lower bound gives a ratio at most $e^{Cn}$, absorbed at speed $n^2$. For the unbounded Gaussian reference, divide the conditional density by $\prod_{i\ne l}(1+|u_i|)^2$ and use Jensen on $[-1,1]$. Beyond a large fixed box of radius $B$ the quadratic term then gives $O(e^{-cm_\alpha B^2})$. Inside the box the wall argument applies, justifying the Gaussian truncation in \eqref{transport}.
\end{proof}

\subsection{Closing the moment equations}
\paragraph{Step 1. Linear response.}
For a vector of analytic velocities $v$ set
\[
 Q_v=\mathbf1_{\alpha=\beta}\frac{v_\alpha(u)-v_\beta(y)}{u-y}
 +s(v_\alpha(u)\partial_1+v_\beta(y)\partial_2)\mathcal K,\qquad
 \M_s v=v W_s'+2Q_v\nu .
\]
The first term vanishes between copies. On the same copy its diagonal is $v_\alpha'$. On the support the level equation gives
\[
 (\M_s v)_\alpha(u)=-2t_\alpha\pv\int\frac{v_\alpha(y)}{u-y}\,d\sigma(y)
 +2s\sum_\beta t_\beta\int\partial_2\mathcal K(\alpha,u,\beta,y)v_\beta(y)\,d\sigma(y).
\]
This operator is invertible modulo constants in the target on each copy. Indeed the principal value sends $U_l(y/2)$ to $T_{l+1}(u/2)$ in Chebyshev notation by the recurrence and the initial value $u/2$. In coefficient norms $\sum|c_l|R^l$ for $R>1$ close to one, this is a shift isomorphism. The analytic second kernel maps into a larger ellipse and gives a compact perturbation. If the output is constant, $\xi=-(v\nu)'$ is neutral on each copy, with inverse square root edges. Integration by parts gives $2L_s\xi=\M_s v$ inside. Pairing with $\bar\xi$ implies $\xi=0$ and then $v=0$. Fredholm inversion and continuity give uniform bounds. Passage to supremum norms costs an arbitrarily small fixed decrease in radius. Choose the walls inside the smallest ellipse and extend the full analytic identity to the walls.

Solve $\M_s v=F_1$ modulo constants. Integration by parts with multiplier $\prod_{b=2}^l X_0(F_b)$ gives
\begin{align}
 \EE_s\prod_{b=1}^l X_0(F_b)
 &=-\EE_s\left(Q_v[X_0,X_0]\prod_{b=2}^l X_0(F_b)\right)\notag\\
 &\quad-n^{-2}\sum_{b=2}^l\EE_s\left(\Pi(vF_b')\prod_{c\ne1,b}X_0(F_c)\right)+O(e^{-cn}).\label{loop}
\end{align}
After division by $n^2$ the differentiated density and divergence give $\Pi(vW_s')+Q_v[\Pi,\Pi]$. The divergence inserts precisely the missing diagonal of the divided difference, since the squared Vandermonde contributes ordered distinct pairs. The smooth part already contains its diagonal. The constant term vanishes by equilibrium and the linear term is $X_0(F_1)$.

\paragraph{Step 2. Bounds for the mixed moments.}
Let $a_l(R)$ bound the absolute mixed expectations on the left for tests of sup norm at most one on ellipse $R$, with $a_0=1$. For $1<R'<R$ insert the double Cauchy formula for $Q_v$ on an intermediate ellipse. Its two resolvent tests are bounded on $R'$ by inverse contour distances. Thus the first term is bounded by $C a_{l+1}(R')$, including at $l=1$, where no derivative of a test occurs. Expanding $\Pi=\nu+X_0$ in the other terms gives for $l\ge2$
\[
 a_l(R)\le C\{a_{l+1}(R')+n^{-2}(a_{l-2}(R')+a_{l-1}(R'))+e^{-cn}\}.
\]
Only finitely many nested ellipses are needed. Lemma~\ref{con} gives $a_5=o(n^{-2})$ and $a_l=o(1)$ for positive $l$. Successively $a_4,a_3=o(n^{-2})$ and $a_2,a_1=O(n^{-2})$. In particular \eqref{loop} gives
$n^2\EE_s X_0(F)X_0(J)=-\nu(v_F J')+o(1)$.
Double Cauchy integration now gives a continuous limit for $n^2\EE_s\mathcal K[X_0,X_0]$. Integrate in $s$ and add the midpoint correction to obtain $c$. The Gaussian integral per copy divided by $m!$ is $(2\pi)^{m/2}m^{-m^2/2}\prod_{l<m}l!$ by the monic Hermite norms. Combining with \eqref{transport} proves Theorem~\ref{secthm}.

\paragraph{Uniformity for the right window.}
Only the within-window gap enters the constrained proof. A varying real analytic field contributes $O(H_0^2)$ to the real increment on the horizontal contour, uniformly by Cauchy's estimate. On common smaller ellipses the inverses persist by the Neumann series uniformly for $0\le s\le1$. Compactness of bounded analytic families on smaller neighborhoods and the preceding moment estimates therefore give the stated uniformity. We always retain the full current value of $D$ in the exponent. The analytic dependence on the field for our application is justified in Section~\ref{geo}.

\section{From positive sums to an indexed zero}\label{root}
The principal difficulty in extracting a level is that a coefficient ratio may retain the wrong phase. We work directly with the polynomial whose zeros are reciprocal eigenvalues.
The rank-one identity below keeps consecutive levels apart. This separation allows us to follow the zero by counting the change in winding number.

\begin{lemma}[Index stability]\label{index}
Let $k,n-k\to\infty$ and $\Lambda>0$ be a scale. Normalize
\[
 F_n(w)=\frac{\det(I-wK_n/\Lambda)}{(-w/\Lambda)^k e_k(K_n)} .
\]
Suppose its coefficients in $(-w)^i$ agree to relative $o(1)$ for each fixed $i$ with positive model coefficients normalized at $i=0$. Assume these are bounded above and away from zero for fixed $i$ and their outward ratios are at most $C e^{-c|i|}$ for large $|i|$. Then the model series has a selected simple positive zero $w_n$ for large $n$ and $\lambda_k=\Lambda w_n^{-1}(1+o(1))$.
\end{lemma}
\begin{proof}
On each compact annulus fix far enough indices that outward ratios including the radii are below $1/2$. Newton's inequalities extend a bound $3/4$ to both tails of the exact coefficients. Thus the difference tends to zero locally uniformly on $\mathbb C^*$. Along any sequence extract a common Laurent limit by diagonal compactness. Its constant coefficient is one.

For $c_0=\sqrt{z(0)z(1)}$ put $Z_{ll}=(x_l-c_0)/(x_l+c_0)$ and $b_l=\sqrt{2c_0d_l}/(x_l+c_0)$. Then $K_n-ZK_nZ=bb^T$. Interlacing and the singular value inequality imply $\lambda_{l+1}\le\rho\lambda_l$ for all $l$, where $\rho=\max_{x\in X}|(x-c_0)/(x+c_0)|^2<1$. This persists under positive diagonal congruences. Summing over nondecreasing index displacements gives
\[
 1\le e_m(K_n)/\prod_{l\le m}\lambda_l\le \prod_{l\ge1}(1-\rho^l)^{-1}.
\]
Indeed a displacement sequence contributes at most $\rho$ raised to its sum, and its increments sum geometrically. The coefficient at $i=-1$ thus keeps $\Lambda/\lambda_k$ inside a compact positive interval. At a subsequential limit of this root simplicity follows from Hurwitz's theorem and the uniform separation of adjacent zeros. On nearby circles on either side there are $k-1$ and $k$ numerator zeros, hence indices $-1,0$. The same indices hold for the model. Its unique intervening zero is positive by conjugation and proximity to the positive limit. The index is nondecreasing with radius on annuli. Shrinking the circles proves relative convergence on every subsequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sharp}]
By complementation $e_{k+i}(K_n)=\det K_n\, e_{j-i}(K_n^{-1})$. Write $m$ for the first $r-1$ fillings. Taylor expansion around the maximizing branch for bounded $m-H$ yields
\[
 n^2P(d-\delta/n,m/n)=n^2D_*(d)-nS\delta-a\delta^2
 -(m-H-p\delta)^TC(m-H-p\delta)+O_i(n^{-1}).
\]
Stirling gives $\G(l+1)/\G(l)=1-1/(12l)+O(l^{-2})$. On a regular compact set the smooth and Gaussian factors can be frozen for bounded changes of filling and their ratios stay bounded throughout a small fixed neighborhood by telescoping. Strict curvature gives a summable majorant $C_i e^{-c|m-H|^2}$ there after removing the common exponent. Outside, localization in Section~\ref{sector} applies. Consequently
\begin{equation}\label{coef}
 e_{k+i}(K_n)=\mathcal A_n(2\pi)^i e^{-nS\delta-a\delta^2}
 \theta_C(H+p\delta)(1+o(1))
\end{equation}
with $\mathcal A_n$ independent of $i$. Apply Lemma~\ref{index} with $\Lambda=2\pi e^{-nS}$.

To reach any phase, pass to one converging phase subsequence and tilt the inverse matrix by a diagonal congruence giving $e^{\beta\cdot m}$ per sector. This preserves localization, since each conditional log weight changes by a bounded amount. Completing the square shifts the phase by $C^{-1}\beta/2$ and multiplies the scale by $e^{\beta\cdot p}$. The lemma applies to the corresponding direct matrix. Thus all phases have simple selected zeros varying continuously. The symmetry $T_{-u}(w)=(-w)^{-1}T_u(1/w)$ proves oddness. Constancy would force $T_u(1)=0$ identically. Its Fourier coefficient at $l$ equals a nonzero Gaussian factor times
$\sum_i(-1)^i e^{-a\delta^2+2\pi\mathrm i(l\cdot p)\delta}$.
By the Jacobi triple product this vanishes precisely for $l\cdot p\in\Z$. Conversely integral $p$ factors out the theta term, leaving selected zero one.
\end{proof}

\subsection{Why a ratio can miss the level}
Let $r_k=e_k(K_n)/e_{k-1}(K_n)$. By \eqref{coef},
\[
 \log(\lambda_k/r_k)=f_q(u)+\log R(u)+o(1),\qquad
 R(u)=\frac{\theta_C(u-p/2)}{\theta_C(u+p/2)} .
\]
\begin{proposition}\label{ratio}
The limiting difference vanishes identically on the phase torus if and only if $p$ is integral.
\end{proposition}
\begin{proof}
The integral case follows from Theorem~\ref{sharp}. Otherwise $R$ has a pole on some complex line through zero. Indeed its multipliers under $\mathrm i\pi C^{-1}e_l$ are $e^{2\pi\mathrm i p_l}$, one of which differs from one. If all line restrictions had removable singularities, $R$ would be bounded where defined on a compact period cell. To see local boundedness at a denominator zero $v$, choose a small circle in $t$ about zero on which the denominator at $(1-t)v$ is nonzero. The bound on the circle persists for nearby $v$ and extends to the center by the maximum principle on each line. By periodicity of the modulus this bounds $R$ globally, contradicting Liouville on the line in direction $C^{-1}e_l$ since $R(0)=1$.

Reflection now gives a zero at $v_0$ on a line $v_0+tb$ after cancellation. If $T_v(R(v))$ vanished identically on the real torus, analytic continuation gives the identity along this line away from isolated exceptions. For fixed $z\ne0$ choose $v_m\to v_0$ there with $R(v_m)=e^{-2am}z$. Reindexing gives
\[
 T_v(e^{-2am}z)=(-z)^{-m}e^{a(m^2+m)}T_{v-mp}(z).
\]
Take a subsequence with $mp\to\xi$ modulo the lattice independently of $z$. On the compact subgroup generated by $p$ (taking the closure), let $s$ be the minimum order at zero of $\theta_C(v_0+tb+y+p/2)$ over subgroup elements $y$. This is finite since the line passes through zero. Division by $t^s$ gives continuous, uniformly bounded functions near zero by Cauchy's formula. Divide the reindexed series by this power at $v_m$. Its Gaussian majorant permits passage to the limit. The resulting Laurent series vanishes for every $z\ne0$, yet some coefficient is nonzero since $ip-\xi$ is dense in the subgroup. This contradiction proves the claim.
\end{proof}

\section{An analytic grid with two occupied intervals}\label{geo}
The example has two separated maxima of the external field. The existing band lowers the effective field near the other maximum, so locating contact requires solving for the charge already present. We certify a local interval of two-band behavior and distinguish it from the larger numerical range.
We now verify the hypotheses instead of assuming a band diagram. We vary the common level $L$ and maximize $\eta(V-L)-I(\eta)$ over positive measures on $X$. Positivity of the minimum of $G$ bounds the mass. Weak compactness, upper semicontinuity and strict concavity give existence, uniqueness and weak continuity in $L$. First variation gives equality of the effective field to $L$ almost everywhere for the maximizing measure and the upper inequality tested against every positive finite-energy measure.

\begin{resultbox}[Certified example]\label{example}
Let $z(0)=0.3$ and $z'(t)=1+15\exp(-625(t-0.65)^2)$. Write $d(L)$ for the maximizing mass. There is a level $3.473<L_c<3.501$ with a regular right band and a single additional contact to the left. For
\[
 d_c=d(L_c)<d<d(3.46)<0.038
\]
there are two regular bands. For all but countably many such $d$, setting $j=\lfloor nd\rfloor$ gives an equidistributed phase. The set of limit points of $\lambda_{n-j}e^{nS(q)}/(2\pi)$ is $[e^{-M_d^*},e^{M_d^*}]$ with $M_d^*=\max_u|f_{1-d}(u)|>0$, where the action uses the current $q$.
\end{resultbox}

\subsection{Localization and a reproducible certificate}
Use $3.46\le L\le3.53$, $U=z([.33,.53])$, $W=z([.725,.96])$ and $W'=z([.74,.96])$. The following strict interval bounds on $V(z(t))$ use exact decimal endpoints.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Parameter set & lower & upper\\\midrule
$[0,.33]\cup[.53,.725]\cup[.96,1]$ & &3.46\\
$[.33,.53]$ &&3.514\\
$[.725,.96]$ &&3.663\\
$[.725,.74]$ &&3.525\\
$[.33,.38]$ &&3.490\\
$\{.435\}$&3.507&\\
$[.81,.85]$&3.64&\\\bottomrule
\end{tabular}
\end{center}
The certificate uses the two attached programs \texttt{field.py} and \texttt{extra.py}. On 3000 or 6000 equal parameter cells, bound $g$ by its endpoint extrema, since $.65$ is a boundary. Integrate the step functions exactly using
$(y+x)\log(y+x)-(y-x)\log|y-x|$. Summation by parts leaves only the jumps. Dropping jumps below $10^{-18}$ before doubling costs less than $10^{-11}$ since the primitive has modulus below 12. Subdivide the test interval, enclosing by the mean value theorem with derivative $2+\log(y+x)+\log|y-x|$. At a crossing use $|v\log|v||\le-r\log r$ for $|v|\le r<.36$. All tests use outward interval enclosures.

The support is contained in $U\cup W$ because $G>0$. A charge of mass $m$ on $[c,c+l]$ has energy at least $m^2\log(8c/l)$ by comparison with the arcsine probability for the logarithmic part and $x+y\ge2c$. Write $h$ and $d-h$ for the two masses. Since $U\subset[.6299,.831]$ and $W\subset[2.084,2.324]$, integrating the level separately gives
\[
 h\le(3.53-L)/6.4<.011,\qquad d-h\le(3.68-L)/8.4<.027 .
\]
Test the upper inequality against the arcsine probability on $z([.81,.85])$. Its length exceeds $.04$, and its potential is at most $\log(472.8)<6.16$ on $W$ and below $.81$ on $U$. Thus $d-h\ge(3.64-L-1.62\cdot.011)/12.32>0$. Within $W$, $G>2.85$, so the right support requires $V\ge L+5.70(d-h)>3.525$. It lies inside $W'$. At $L=3.46$ absence of left mass would give $V-2G\eta>3.505-2\cdot.74\cdot.027>3.46$ near $z(.435)$, which is impossible. At $3.53$ the left mass vanishes.

\subsection{Curvature and soft edges}
Write $X=[x_-,x_+]$, $w_0=1-g$. Differentiating after removing the constant density gives
\[
 -V''/2=\int_X\frac{g(y)}{(x+y)^2}\,dy+\frac1{x-x_-}+\frac1{x_+-x}
 +\fp\int_X\frac{w_0(y)}{(x-y)^2}\,dy .
\]
The finite part subtracts $2w_0(x)/\epsilon$ on deleting a symmetric interval of radius $\epsilon$. Convexity on radius $R$ bounds this part below by $-2w_0(x)/R$ using the tangent line. For $s=25(t-.65)$ its second derivative in $x$ has the sign of $2s^2-1-(4s^2+1)15e^{-s^2}$, positive for $|s|\ge1.905$. On $U$ use $R=.015$ and $w_0<.002$. On $W'$ above $2.12$ use $R=.03$ and $w_0<.014$. For $2.1026<x<2.12$ take $R=x-2.086$ and add the contribution of $[1.5,2.085]$ where $w_0>.28$. The resulting bound
$-.174/R+.28/(R+.001)-.28/(x-1.5)$ is positive for $.0166<R<.034$. The endpoint checks in the certificate then give $-V''>2$ on both windows.

For a nonempty component $\mu$ freeze the smooth terms at equilibrium and write
\[
 Q(x)=-V(x)+2\int\log(x+y)d\eta(y)-2\int\log|x-y|d(\eta-\mu)(y).
\]
Then $Q''\ge -V''-2d/(2\cdot.6299)^2>1$. For $J(Z)=\int d\mu(x)/(Z-x)$, transport at velocity $1/(Z-x)$, taking real and imaginary parts, gives
\[
 (2J-Q')^2=Q'^2-4\int\frac{Q'(Z)-Q'(x)}{Z-x}d\mu(x).
\]
Indeed the divided difference gives $J^2=\int Q'(x)d\mu(x)/(Z-x)$. The right side is analytic near the window. Thus $J$ is locally bounded and Stieltjes inversion gives a continuous density without a singular part. The potential inequalities now hold pointwise. A gap between two support points would make $Q-2\int\log|x-y|d\mu(y)$ strictly convex there and below its minimum. This also excludes exterior equality in a populated window.

For the resulting interval $[A,B]$ divide $J$ by $\sqrt{(Z-A)(Z-B)}\sim Z$. Its jump is determined by $J_++J_-=Q'$, and endpoint circles disappear by boundedness. Cauchy integration and subtraction of the constant in the arcsine principal value give
\[
 \mu'(x)=\frac{\sqrt{(x-A)(B-x)}}{2\pi^2}
 \int_A^B\frac{Q'(y)-Q'(x)}{y-x}\frac{dy}{\sqrt{(y-A)(B-y)}}.
\]
The analytic factor exceeds $1/(2\pi)$ up to both endpoints. Finally $G(g\,dx-\eta)$ is at most $L/2$ on $X$, equal on the bands, and zero on the imaginary axis and at infinity. Hopf's lemma on both sides implies $g-\eta'>0$ inside each band. At the endpoints this follows from the soft edges. This proves strict nonsaturation.

\subsection{Independent variation and the transition level}
Parameterize each band by $x=c_\alpha+r_\alpha s$ on $[-1,1]$ with measure $\sqrt{1-s^2}\,F_\alpha(s)ds$. The equations are the masses and
\[
 \frac2{r_\alpha}\pv\int_{-1}^1\frac{\sqrt{1-y^2}F_\alpha(y)}{s-y}dy
 =Q_\alpha'(c_\alpha+r_\alpha s).
\]
In exponentially weighted summable Chebyshev coefficients the left side sends $U_j$ to $2\pi T_{j+1}/r_\alpha$. The smooth integral terms extend to a larger ellipse. The differential is Fredholm of index zero per component, since one missing constant and one mass equation are balanced by two endpoint variables. In its kernel the physical variation $\chi$ has zero individual masses. On interior compact sets differentiating the level derivative gives $(G\chi)'=0$ in distributions. Motion of the evaluation point contributes zero since the original level is constant. Lemma~\ref{curv}'s differentiation argument gives continuity up to the endpoints. Thus $I(\chi)=0$. The coefficients of the inverse square root singularities are nonzero multiples of the endpoint velocities, so the velocities vanish and then the profile variations vanish. Analytic implicit inversion proves regular dependence, including on a perturbing analytic field on a larger neighborhood. Curvature and the strict margins persist. This argument also works with only the right window.

The mass decreases strictly with $L$ by adding the two maximality inequalities and using uniqueness and positivity of the right mass in case of equality. Let $L_c$ be the first level above 3.46 with zero left mass. Weak continuity gives existence. The shrinking band has length at most $4\sqrt h$ by the density bound. Its potential is uniformly $O(h\log(e/h))$ by $\eta'\le1$. Thus at the threshold
\[
 L_c=\max_U(V-2G\eta_c),
\]
with a unique interior maximizer $x_c$ by strict concavity. The right endpoints converge by the lower square root bound and weak convergence. We have $(3.64-L_c)/12.32\le d_c\le(3.663-L_c)/8.4$. Testing at $z(.435)$ gives $L_c>3.507-1.48(3.663-L_c)/8.4$, hence $L_c>3.473$. If $L_c\ge3.501$, then $x_c>z(.38)>.68$ and $G(x_c,y)>.60$ on the right. This would give $L_c+1.20(3.64-L_c)/12.32<3.514$, impossible.

To finish Theorem~\ref{example} put $u_0(d)=h_*(1-d)$. Its derivative is positive by Lemma~\ref{curv}. The derivative charge minimizes energy at unit mass on both bands together, so its energy is bounded above by testing on the right interval whose length stays positive. It is bounded below by $u_0'(d)^2\log(8x_-/l)$ with $l$ the left length. Hence $u_0'\to0$ at birth. Analyticity excludes affinity on any subinterval. Outside a countable set, $1,d,u_0(d)$ are rationally independent by isolated zeros. Weyl's criterion gives equidistribution of $(\{nd\},\{nu_0(d)\})$. Replacing $d$ by $(\lfloor nd\rfloor+1/2)/n$ shifts the second coordinate by $u_0'(d)(1/2-\{nd\})+O(1/n)$, preserving its uniform law. Continuity, oddness and Theorem~\ref{sharp} give the claimed interval.

\paragraph{Averaging over levels.}
In fact no arithmetic exclusion is needed when sampling all levels with $d=(j+1/2)/n$ in a fixed closed interval $I$ of positive length strictly inside the certified range. The pairs $(d,nu_0(d)\bmod1)$ converge in distribution to normalized length on $I$ times uniform phase. For each nonzero integer $b$, split the levels into blocks of length $m=\lfloor n^{1/3}\rfloor$. Linearizing $bnu_0$ costs $O_b(m^2/n)$ per phase. The normalized geometric sum on a block starting at $d$ is bounded by $\min(1,(2m\,\mathrm{dist}(bu_0'(d),\Z))^{-1})$. There are only finitely many resonances on $I$ by analyticity and nonaffinity. Remove arbitrarily small neighborhoods of them and use uniform decay on the remainder. A continuous weight in $d$ may be frozen on each block, which proves the claim. Thus the mean square of $\log(\lambda_k/r_k)$ over this interval tends to the integral of $(f_q+\log R)^2$ against that product measure, strictly positive by Proposition~\ref{ratio}.

\section{The energy of a newborn band}\label{energy}
We now compute the cost of assigning a small mass to the new interval. The right interval responds to this transfer, and its response enters the constant inside the logarithm. Keeping this constant requires one more term than the leading logarithmic birth law.
We work near the contact in Theorem~\ref{example}. The argument uses a regular right band, one nondegenerate left contact, fixed separation, and strict loss elsewhere. Write $D_R(d)=P(d,0)$ and let $\eta_R(d)$ be the right maximizer continued through $d_c$. Set
\[
 F_d=V-2G\eta_R(d)-D_R'(d),\qquad x_d=\arg\max_U F_d,\quad
 \mathfrak a_d=-F_d''(x_d),\quad g_*(d)=F_d(x_d).
\]
Let $\omega_c=\partial_d\eta_R(d_c)$, $a_c=I(\omega_c)$ and $E_c=a_c-G\omega_c(x_c)$. The potential of $\omega_c$ equals $a_c$ on the right band. The maximum principle gives $0<E_c<a_c$. Consequently $g_*(d_c)=0$, $g_*'(d_c)=2E_c$ and $D_R''(d_c)=-2a_c$.

\begin{figure}[ht]
\centering\includegraphics[width=.83\linewidth]{contact.pdf}
\caption{Left window at the estimated critical level. The existing right charge lowers the field. The adjusted curve touches the level at its maximum. The two curves use the same grid coordinate. The plot illustrates the threshold equation and plays no part in the certificate.}
\end{figure}
For a left measure $\rho$ remove its self-energy for the moment and put
\[
 \RR(d,\rho)=\rho(V)+
 \max_{\nu(W')=d-\rho(U),\ \nu\ge0\ {\rm on}\ W'}
 \{\nu(V-2G\rho)-I(\nu)\},
\]
where $\nu$ is supported on $W'$. Its first variation is
$P_\rho(x)=V(x)-2G\nu(x)-L_{\rm right}$ with the current right level. Its second differential has a bounded analytic kernel on a fixed product neighborhood of $U$. Indeed the right value is analytic by Section~\ref{geo}, with the logarithmic singularity fixed by the affine coordinate change. Insert two directions $(-1,-2G(\cdot,x))$ into its differential, one for each variable. Separation makes these analytic directions uniformly bounded. Define
\[
 \mathcal J_d(x,y)=-\tfrac12\RR_{\rho\rho}(d,0)(x,y),\qquad
 \kappa(d)=4x_d^2\mathfrak a_d e^{2\mathcal J_d(x_d,x_d)},\qquad\kappa_c=\kappa(d_c).
\]
In particular the change of the right charge matters. At $d_c$ the response $\sigma_y$ to a unit source at $y$ has mass $-1$ and satisfies $G\sigma_y+G(\cdot,y)=\ell_y$ on the right band. Pairing with $\omega_c$ gives $\ell_y=G\omega_c(y)-a_c$, so $\mathcal J_{d_c}(x,y)=G\sigma_y(x)-\ell_y$.

\begin{resultbox}[Birth law]\label{birth}
For $h>0$ small, with an analytic remainder up to $h=0$,
\begin{equation}\label{normal}
 P(d,h)=D_R(d)+hg_*(d)+h^2\left(\tfrac12\log\frac h{\kappa(d)}-\tfrac34\right)+h^3 R_3(d,h).
\end{equation}
At $h=h_*(q)$, $\epsilon=d-d_c\downarrow0$,
\[
 h\log(e\kappa_c/h)=2E_c\epsilon+o(h),\qquad
 2C=\log(\kappa_c/h)+o(1),\qquad -Cp\to E_c .
\]
\end{resultbox}

\begin{proof}
\textit{Step 1. Scale the small interval.} 
Set $r_0=\sqrt h$, $x=x_d+r_0 y/\sqrt{\mathfrak a_d}$ and express $\rho$ as $h$ times a probability in this coordinate. The ordinary logarithmic equilibrium equation has external derivative
\[
 Q'(y)=\frac{-P_\rho'(x)+2\int(x+z)^{-1}d\rho(z)}{r_0\sqrt{\mathfrak a_d}} .
\]
Seek the probability as the image of $H_0(s)\sigma(ds)$ under $y=\alpha+\gamma s$. At zero the division is removable and $Q'(y)=y$. The right problem uses the actual mass of $\rho$ even before imposing normalization. Thus all dependencies are analytic on any fixed disk for sufficiently small $|r_0|$. With $d\omega=ds/(\pi\sqrt{4-s^2})$ and $p_0(s)=\gamma Q'(\alpha+\gamma s)$ solve
\[
 \int p_0\,d\omega=0,\quad \int sp_0\,d\omega=2,\quad
 H_0(s)=\int\frac{p_0(s)-p_0(v)}{s-v}d\omega(v).
\]
At $(r_0,\alpha,\gamma,H_0)=(0,0,1,1)$ the differential in the unknowns is block triangular with diagonal $1,4,\mathrm{Id}$. The divided difference is bounded in the disk algebra since $p_0$ extends to a larger disk. Analytic inversion applies. The transform
$\frac12\sqrt{Z^2-4}\int p_0(v)/(Z-v)d\omega(v)$
is $1/Z+O(Z^{-2})$ at infinity and has the required jump and boundary sum. This verifies both normalization and equilibrium. Positivity persists. Strict convexity near the maximum gives the exterior inequality there, and away from it the fixed loss persists. Strict positivity of the Green energy proves optimality.

\textit{Step 2. Construct the change of variables.} 
We will need an analytic transport $Y(s)=x_d+r_0 T(s)/\sqrt{\mathfrak a_d}$, $T(s)=s+O(r_0)$ on arbitrarily large fixed disks. Before the affine map, interpolate the profile linearly from one to $H_0$. The velocity at time $\tau$ is
\[
 -\frac{\int_{-2}^s(H_0(v)-1)\sqrt{4-v^2}\,dv}
 {(1+\tau(H_0(s)-1))\sqrt{4-s^2}} .
\]
The numerator has zero total integral, so continuation about either endpoint changes both signs and the quotient is analytic there, vanishing at the endpoint. It is $O(r_0)$ on smaller disks. Its flow realizes the transport by the continuity equation.

\textit{Step 3. Recover the energy and the filling.} 
Changing the sign of $r_0$ reflects the scaled solution by uniqueness. After removing $h^2\log|r_0|$ the value is analytic and even in $r_0$. Its coefficient at $h^2$ is the semicircle value $-3/4$, minus $\log(2x_d\sqrt{\mathfrak a_d})$ from scaling and the smooth denominator, minus $\mathcal J_d(x_d,x_d)$ from the right response. This proves \eqref{normal}. Setting $P_h=0$ first gives $\epsilon=O(h\log(1/h))$, by absorbing the $O(\epsilon^2)$ term. Substituting again yields the stated additive $o(h)$, which resolves the constant inside the logarithm. Finally $2C=-P_{hh}$ and $-2Cp=P_{dh}$. The Schur complement gives $a\to a_c$.
\end{proof}

For fixed $-1/2<u<1/2$ the single nearest integer gives
$e^{Cu^2}\theta_C(u+p\delta)\to e^{2uE_c\delta}$. The squared distance to the integers is 1-Lipschitz and $C|p|$ is bounded, so the normalized series has a summable Gaussian majorant on compact annuli. The selected root for the unmodulated series is one by Jacobi's product. Hence $f_q(u)\to2E_cu$. At $u=1/2$ oddness gives zero. In the layer $u=1/2+y/C$ the two nearest integers instead give
$e^{C/4}\theta_C(u+p\delta)\to2\cosh(y-E_c\delta)$.
These are limits of the regular profile. We next allow $n$ and the geometry to vary together.

\section{A small band with an arbitrary sublinear filling}\label{small}
Write $W_{M,m}$ for the inverse-minor sum with $m$ holes in $U$ and $M-m$ in $W'$. The large right band can still be treated by Theorem~\ref{secthm}. Applying its multiband conclusion directly to the shrinking band would lose the lower bound on the masses in the inverse operator.
We therefore integrate out the right band first and retain the exact finite-dimensional integral on the left.

\begin{resultbox}[Uniform small-band estimate]\label{smallthm}
For every $M/n=d_M\to d_c$ and $0\le m=o(n)$,
\begin{equation}\label{smallEq}
 \frac{W_{M,m}}{W_{M,0}}=\G(m)
 \exp\!\left(n^2[P(d_M,m/n)-D_R(d_M)]\right)(1+o(1)).
\end{equation}
The error is relative, including when the ratio tends to zero.
\end{resultbox}

\subsection{Conditioning on the left nodes}
Put $h=m/n$ and $\rho_n=n^{-1}\sum_{l=1}^m\delta_{x_l}$ for a selected left configuration. On a fixed complex enlargement of the right window the field perturbation $-2G\rho_n$ has norm $O(h)$ uniformly even for closely spaced left nodes. Section~\ref{geo} supplies the analytic right map and Theorem~\ref{secthm} gives a quotient of smooth factors tending uniformly to one. Also $\G(M-m)/\G(M)=1+O(h)$ by telescoping. Left midpoint corrections cost $O(h)$ in the logarithm. Thus, with relative error $o(1)$, the ratio is
\begin{equation}\label{left}
 \frac{(2\pi)^{-m}}{m!}\sum_{x_1,\ldots,x_m\in U}
 e^{n^2(\RR(d_M,\rho_n)-D_R(d_M))}
 \prod_l\frac{d_l}{2x_l}\prod_{l<b}\left(\frac{x_l-x_b}{x_l+x_b}\right)^2 .
\end{equation}
Here the node weights follow the selected nodes and the sum is ordered. The power comes from $(2\pi)^m(4\pi^2)^{-m}$.

Replace all sums with their integrals. With other variables fixed, subtract the value with the variable removed. Its analytic exponent is $nF_{d_M}(x)+O(m+1)$ by the bounded second differential. At height $H_0$ the real excess above $ng_*(d_M)$ is at most $CnH_0^2+O(m+1)$, including the upper bound for the pairs. At the endpoints of the left window there is a fixed loss per $n$. The midpoint contour of Section~\ref{sector} gains $2\pi nH_0$ horizontally. Jensen on a fixed small interval about the maximum bounds the real integral below by $\exp(n(g_*(d_M)-\epsilon)-O_\epsilon(m+1))$, since the averaged log distances are bounded below. Choose height first and then $\epsilon$ smaller than both gains. This proves relative exponential accuracy for each replacement because $m=o(n)$.

\subsection{Centering at the actual equilibrium}
\paragraph{Step 1. Localize the particles.}
Suppose first $m\to\infty$. Use the scaled coordinate of Theorem~\ref{birth}. Given the other labels, the log density of a single label, up to a constant, is at most
$-cm y^2+Cm+2\sum_{b\ne l}\log|y-y_b|$
by quadratic loss from the maximum and the bounded right response. On $[-1,1]$ the smooth part is at least $-Cm$. Divide by $\prod_{b\ne l}(1+|y_b|)^2$ and integrate on this interval using Jensen. The denominator is at least $e^{-Cm}$ since the mean of $\log(|y-v|/(1+|v|))$ is uniformly bounded below. The quadratic term absorbs the logarithmic growth in the tail. Thus restricting to the image under $T$ of a large fixed box $[-B,B]$ costs $O(e^{-cm})$ relatively after summing over labels. The same holds for the Gaussian reference.

\paragraph{Step 2. Cancel the first variation.}
Let $\rho=hY_\#\sigma$, $\Xi=\sum_l\delta_{s_l}-m\sigma$ in the transported variables, and
\[
 J_r(s,v)=\log\frac{Y(s)-Y(v)}{(s-v)(Y(s)+Y(v))},\qquad r=\sqrt h .
\]
The diagonal is $\log(Y'(s)/(2Y(s)))$. Relative to $\prod_{l<b}(s_l-s_b)^2 e^{-m\sum s_l^2/2}$ the log integrand in \eqref{left}, excluding its prefactor, is exactly
\begin{align}
 &n^2(P(d_M,h)-D_R(d_M))+3m^2/4+Z_1,\notag\\
 Z_1={}&J_r[\Xi,\Xi]+\int_0^1(1-\tau)\RR_{\rho\rho}(d_M,\rho+\tau(\rho_n-\rho))
 [Y_\#\Xi,Y_\#\Xi]\,d\tau .\label{cent}
\end{align}
To see the cancellation, use $n(\rho_n-\rho)=Y_\#\Xi$. The linear term pairs $\Xi$ with
$nP_\rho(Y(s))+2m J_r\sigma(s)+ms^2/2$, constant by subtracting the two equilibrium equations and continuing analytically. This exact cancellation avoids an assumption that $m^3/n$ is small.

Choose $R>4(B+2)$ inside the transport disk. After subtracting $\log(r/(2x_{d_M}\sqrt{\mathfrak a_{d_M}}))$, the first kernel has analytic norm $O(r)$ on the product disk by the derivative estimate for $T$. The second kernel after composition differs from a constant by $O(r)$ there, uniformly even though it depends on the sample. Neutrality and two Cauchy formulas give
\[
 |Z_1|\le CrY_0^2,\qquad Y_0=\sup_{|z|=R}\left|\int (z-s)^{-1}d\Xi(s)\right|.
\]

\begin{lemma}
Under the Gaussian reference, $\EE[\mathbf1_{\max |s_l|\le B} e^{c_0Y_0^2}]\le C_0$ with constants independent of $m$.
\end{lemma}
\begin{proof}
Use the Hermitian Gaussian matrix $A$ with density proportional to $e^{-m\Tr A^2/2}$ in the trace metric, whose eigenvalue density is the reference by unitary diagonalization. Cut off its operator norm between $B$ and $B+1$ by a Lipschitz function $\chi$. On the support put $Z=\Tr(z-A)^{-1}$, $|z|=R/2$ or $R$. Gaussian integration by parts using $\sum E_l D E_l=\Tr(D)I$ for an orthonormal Hermitian basis gives
\[
 z\EE(\chi Z)=m\EE\chi+m^{-1}\EE(\chi Z^2)+O(e^{-cm}).
\]
The cutoff derivative is supported on the exponentially small tail. Gaussian Poincar\'e bounds the variance of $\chi Z$ by a constant since the trace gradient is $O(\sqrt m)$ and the $O(m)$ cutoff term is exponentially rare. Replacing $\chi$ by $\chi^2$ in the quadratic term has exponentially small cost. Hence $u=\EE(\chi Z)/m$ satisfies $u^2-zu+1=O(m^{-2})$. The small solution gives the semicircle transform with trace error $O(m^{-1})$.

Metric projection onto the convex operator norm ball of radius $B$ is nonexpansive in the trace metric. The projected trace is globally $O(\sqrt m)$-Lipschitz with mean changed by $O(me^{-cm})$. Gaussian concentration applied to real and imaginary parts gives an exponential moment of the squared centered modulus at each point of $|z|=R/2$ with a common small coefficient. The exterior Cauchy formula bounds the squared supremum at $R$ by a constant times the mean square on $R/2$. Jensen proves the assertion.
\end{proof}

It follows that $\EE[\mathbf1_{\rm box}|e^{Z_1}-1|]=O(r)$ by $|e^z-1|\le |z|e^{|z|}$. Restoring both tails costs $O(e^{-cm})$ relatively. Thus for $m\to\infty$ the relative error from this Gaussian comparison alone is
\[
 O\!\left(\sqrt{m/n}+e^{-cm}\right).
\]
The earlier comparison with the right band still contributes its own $o(1)$. For bounded positive $m$, fix $B$ first, use bounded total variation on the box and then let $B\to\infty$ using the conditional tail $Ce^{-cmB^2}$ for large $B$. At zero the identity is exact. Inserting the Hermite integral proves \eqref{smallEq} along every allowed sequence, hence uniformly on any family where the two limits hold uniformly.

\section{Matching the Barnes and theta formulas}\label{matching}
We first allow the new interval to contain any sublinear number of holes. The reference filling below is integral, so it also works before a continuous left band has appeared. We then recover the smooth two-band prediction and identify the smaller range where one may freeze the coefficients at the threshold.
The delicate case occurs close to a half-integer phase. There the theta sum itself can be small, and an absolute error estimate would lose the information needed to locate the zero.

Choose a sufficiently small fixed $\eta>0$. On $0\le m\le\lfloor\eta n\rfloor$ set
\[
 U_m=n^2[P(d,m/n)-D_R(d)]+\log\G(m),\qquad \Gamma_m=U_{m+1}-U_m .
\]
Use the smaller maximizer $l$ in a tie and put $r_+=e^{\Gamma_l}$, $r_-=e^{-\Gamma_{l-1}}$ if $l>0$, with $r_-=0$ at zero. Define
\[
 \mathcal T(w)=\sum_{i\in\Z}(-w)^i e^{-a_c\delta^2}
 \left(1+r_+ e^{-2E_c\delta}+r_- e^{2E_c\delta}\right),
 \qquad\delta=i+1/2 .
\]
\begin{resultbox}[Transition and matching]\label{transition}
For any sequence $d\to d_c$ the selected zero $w_{\rm tr}$ of $\mathcal T$ exists for all sufficiently large $n$ and
\begin{equation}\label{tr}
 \lambda_k=2\pi\exp\{-nP_d(d,l/n)\}\,w_{\rm tr}^{-1}(1+o(1)).
\end{equation}
On the two-band side, if $H=nh_*(q)\to\infty$, formula \eqref{sharpEq} also holds at the current parameters, uniformly including half-integer phases. If $|t|=|n(d-d_c)|=o(\sqrt n)$, the frozen version below holds. The two forms overlap for $\log n\ll t\ll\sqrt n$, meaning $t/\log n\to\infty$ and $t/\sqrt n\to0$.
\end{resultbox}

\subsection{Three neighboring sectors}
Uniqueness of the optimum at $d_c$ gives $l=o(n)$ since $\log\G(m)=O(\log(m+2))$. From \eqref{normal} and bounded second differences of $\log\G$,
\[
 \Gamma_m-\Gamma_{m-1}=\log(m/n)+O(1),\qquad m\ge1
\]
where both differences exist. At $m=1$ use the continuous extension of $h^2\log h$ at zero. Thus $U_m$ is strictly concave on the indicated lattice for small $\eta$, and $r_+r_-=O(l/n)$ for $l>0$.

\paragraph{Step 1. Truncate the positive sum.}
For clarity we detail the truncation of the actual sum. Labels outside the two windows cost exponentially little by the common-level argument of Section~\ref{sector}. For each fixed $\epsilon>0$, $m/n\ge\epsilon$ loses a fixed amount at speed $n^2$ by uniqueness at the threshold and weak compactness. The right-only sector gives the matching lower bound at that speed. Diagonalizing over $\epsilon=1/b$ and $|i|\le b$ gives $R_n=o(n)$ with relative tail $o(1)$ for each fixed $i$. Enlarge it to exceed $2l+10$ and, on the two-band side, $2H+10$. Theorem~\ref{smallthm} applies uniformly up to this cutoff.

\paragraph{Step 2. Compare the remaining sectors.}
For $M=j-i$ the shift is $-\delta/n$. Restoring the right-only sector cancels $D_R$ in the exponential of \eqref{smallEq}. The remaining right factors vary by $1+o(1)$ for fixed shifts. In the central sector the exponent increment is
\[
 -nP_d(d,l/n)\delta-a_c\delta^2+o(1)
\]
since $P_{dd}\to-2a_c$. The log ratios for the neighbors change by $\mp2E_c\delta+o(1)$ since $P_{dh}\to2E_c$. The next outward ratios vanish by the diverging negative second differences, and all further terms are dominated by a geometric sum. After complementation and normalization the coefficients of Lemma~\ref{index} agree with those of $\mathcal T$ divided by its constant coefficient. The positive bracket is bounded below by one and above by $1+2e^{2E_c|\delta|}$. Its log derivative in $\delta$ is bounded by $2E_c$. Thus the lemma proves \eqref{tr}.

\subsection{Why the selected zero remains simple}
Here is a direct check on the limiting series, independent of the matrix gap. Every limiting pair of ratios lies on the coordinate axes. With $a=a_c$, $E=E_c$ put $T_0(w)=\sum_i(-w)^i e^{-a(i+1/2)^2}$ locally in this subsection. If only $r_-$ is nonzero, the series is $T_0(w)+r_-e^E T_0(cw)$, $c=e^{2E}$. Write $Q=e^{-2a}$, so $1<c<Q^{-1}$. By Jacobi's product the zeros of $T_0$ are the simple points $Q^j$. The quotient $T_0(cw)/T_0(w)$ is the locally uniform limit away from poles and zero of $P_N(cw)/P_N(w)$ for
\[
 P_N(w)=w^{-N-1}\prod_{j=-N}^N(1-w/Q^j).
\]
Indeed the extra inverse power relative to the product for $i-1/2$ implements the direct convention. All finite residues are positive since $x$ and $cx$ contain no intervening root for each pole $x$. The polynomial part is constant. The quotient therefore has negative imaginary part in the upper half plane and negative derivative on real pole-free intervals. Strictness persists from the residue at one. For negative real arguments the quotient is positive, as is clear from the product. There is exactly one solution of the quotient equation with value $-e^{-E}/r_-$ in each $(Q^j/c,Q^j)$. The solution in $(1/c,1)$ has indices $-1,0$ by continuous deformation from zero ratio, using radii in $(Q,1/c)$ and $(1,1/(cQ))$. Inversion handles the other axis. Compactness gives stability for bounded nonnegative ratios whose product tends to zero.

\paragraph{A limitation of the argument.}
Independent ratios on the entire unit square do not enjoy this conclusion in general. For $a=5$, $r_+=r_-=1$, symmetry gives a zero at one. Up to a common sign the derivative there is the alternating sum with magnitudes
\[
 B_l=(2l+1)e^{-5(l+1/2)^2}\bigl(1+2\cosh((2l+1)E)\bigr),\quad l\ge0 .
\]
For $4\le E\le4.9$ successive ratios for $l\ge1$ are at most $(5/3)e^{-20+9.8}<0.000063$. At the two endpoints $B_1/B_0$ is below .42 and above 2.43 respectively. Thus the derivative vanishes somewhere in between. Oddness of $e^{x/2}\mathcal T(e^x)$ gives multiplicity at least three. This example concerns unrestricted coefficients. The vanishing product is a sufficient structural condition here.

\subsection{A relative estimate when the theta sum is small}
Let $H\to\infty$ and $H/n\to0$ on the two-band side. For fixed $i$ and bounded $x=m-H$ the exact expansion is
\begin{align}
 n^2P(d-\delta/n,m/n)
 &=n^2D_*(d)-nS\delta-a\delta^2-C(x-p\delta)^2\notag\\
 &\quad+O_i((1+|x|)^3/H).\label{match}
\end{align}
Indeed $P_{hhh}=1/h+O(1)$ and the other third derivatives are bounded. Also $\G(m)/\G(\lfloor H\rfloor)=1+O((1+|x|)/H)$ there. By Theorem~\ref{birth}, $2C=\log(n\kappa_c/H)+o(1)$ and $Cp\to-E_c$.

The nearest integer $m_0$ to $y=H+p\delta$ has weight at least $e^{-C/4}$. For every integer $m$,
\[
 \frac{e^{-C(m-y)^2}}{e^{-C(m_0-y)^2}}
 \le e^{-C|m-m_0|(|m-m_0|-1)} .
\]
Keep all terms within distance three of $H$. At either boundary the first outward ratio of the model sector weights at $d-\delta/n$ is $O_i(e^{-2C})$ by \eqref{match}. The ratios decrease thereafter by discrete concavity up to $R_n$. Beyond it the relative cutoff already applies. The full Gaussian sum has the same relative tail bound, including its negative indices. On the retained finite set the log error is uniformly small. Positivity bounds the ratio of the two sums between the smallest and largest termwise ratios, even at a tie. This proves \eqref{coef} with relative $o(1)$ at moving parameters. An additive estimate before normalization would not suffice.

For $C\ge1$, $|(\log\theta_C)'|\le K C$ by comparing the first absolute centered moment to the nearest integer. Since $C|p|$ stays bounded, after division by the central coefficient the model coefficients obey the ratio bounds of Lemma~\ref{index}, and each fixed one stays uniformly positive. That lemma proves \eqref{sharpEq}. At zero shift the same localization shows $l-H=O(1)$, and
\[
 \Gamma_l=2C(H-l-1/2)+O(1/H),\qquad
 n(P_d(d,l/n)-D_*')=-2Cp(l-H)+O(1/n).
\]
The change of scale is therefore part of the matching. Both expressions approximate the same ordered level relatively.

\subsection{The frozen Barnes formula}
Write $G_{\rm B}(m+1)=\prod_{b=0}^{m-1}b!$ for the Barnes function at integers. Define
\[
 U_m^0=2E_c mt-\tfrac12m^2\log(n\kappa_c)+\log G_{\rm B}(m+1)-\tfrac m2\log(2\pi),
\]\[
 t_m=\frac{(m+1/2)\log(n\kappa_c)+\log(\sqrt{2\pi}/m!)}{2E_c}.
\]
For $|t|+m=o(n)$, equation \eqref{normal} gives
\begin{align}
 U_m-U_m^0&=O((mt^2+m^2|t|+m^3)/n),\notag\\
 \Gamma_m-2E_c(t-t_m)&=O((1+|t|+m)^2/n),\label{step}\\
 nP_d(d,m/n)&=nL_c-2a_ct+2E_cm+O((|t|+m)^2/n).\notag
\end{align}
After removing $h^2\log h/2$ the discarded terms in the energy difference are $h(d-d_c)^2,h^2(d-d_c),h^3$ times analytic coefficients. This proves the difference estimate directly, without differentiating unknown asymptotic errors.

For fixed $m$ and $|M-nd_c|=O(\log n)$ we obtain
\[
 \frac{W_{M,m}}{W_{M,0}}=
 \frac{G_{\rm B}(m+1)}{(2\pi)^{m/2}}(n\kappa_c)^{-m^2/2}
 e^{2E_c m(M-nd_c)}(1+o(1)).
\]
At the eigenvalue level a wider range is available. For $|t|=o(\sqrt n)$ choose the smaller maximizer $l$ of $U^0$ on the same finite window. Both maximizers are $O(1+|t|)$ by concavity and the negative forward difference at $\lceil1+|t|\rceil$. At this reference sector the true neighbor ratios are at most $1+o(1)$ by \eqref{step}. Repeating the three-sector proof permits the substitutions
\[
 r_+=e^{2E_c(t-t_l)},\qquad
 r_-=e^{-2E_c(t-t_{l-1})}\ (l>0),\qquad
 -nP_d=-nL_c+2a_ct-2E_cl
\]
in \eqref{tr}, with $r_-=0$ at zero. The finite window is essential since the frozen Barnes expression eventually grows at fixed $n$.

At $t=t_m+s$ with bounded $s$, still in this range and $m=o(n)$, normalize by sector $m$ even if its neighbor is slightly larger. The bracket in $\mathcal T$ becomes $1+e^{2E_c(s-\delta)}$ and the scale is $2\pi e^{-nL_c+2a_ct-2E_cm}$. Far from both neighboring thresholds only one term remains and the selected zero tends to one. The implicit birth law implies $H\to\infty$ for $t/\log n\to\infty$ on the positive side. In the overlap at a transition, bounded neighboring log ratio and the diverging step give $|m-l|\le1$ for the true maximizer, hence $m-H=O(1)$. Equations \eqref{match} and \eqref{step} yield
\[
 2C(H-m-1/2)=2E_cs+o(1).
\]
Thus $y=E_cs+o(1)$ in the narrow phase layer of Section~\ref{energy}. The factor $1+e^{2E_c(s-\delta)}=2e^{E_c(s-\delta)}\cosh(E_c(s-\delta))$ accounts for the corresponding rescaling of the zero. This completes Theorem~\ref{transition}.

\section{Numerical checks and their scope}
We compare log eigenvalues throughout. The first tests the dependence on the phase across a broad range of indices. The second tests how a single new hole changes a coefficient near the transition. Only the inequalities in Section~\ref{geo} and the sign checks for the counterexample use interval arithmetic.
The last experiment keeps the full constrained energy and varies only the normalization of the left interval.

\paragraph{Regular prediction.}
For $.30<q<.93$ we interpolate $h_*,S,C,p,a$ from equilibrium data on grids of resolution 800 and 1600. The latter gives the table below. The prediction uses no spectral input. We then use the supplied log spectra to compute the exact-matrix coefficient ratios numerically by the elementary symmetric recurrence in logarithmic arithmetic. Errors are absolute differences of logarithms, with RMS taken over the sampled levels. The columns compare $2\pi e^{-nS}$, $r_k$ and \eqref{sharpEq}.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}\toprule
$n$ & Levels & Max, action & Max, ratio & Max, selected & RMS, selected\\\midrule
100 &63& .96436&.07445&.03685&.01296\\
150 &94& .96573&.07545&.02564&.00826\\
180 &113&1.02598&.07495&.01871&.00665\\\bottomrule
\end{tabular}
\end{center}
The maximum change in the selected prediction on mesh refinement was below .0012 in log units. This comparison gives no certified error bound. In particular $.07<d<.70$ is disjoint from the interval proved in Theorem~\ref{example}. The numerical persistence of two bands over that wider range remains outside the theorem.

\paragraph{Threshold from the right response.}
We discretize the active right interval, find the level for zero excess at the left maximum and solve the response equation with signed mass $-1$. The resolution $N_{\rm grid}$ counts cells on the full parameter interval before restriction to the right window.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}\toprule
$N_{\rm grid}$ & $d_c$ & $L_c$ & $E_c$ & $\kappa_c$\\\midrule

2000&0.01444892&3.4899389&4.55722&81333\\
4000&0.01444791&3.4899403&4.55689&81293\\
8000&0.01444741&3.4899410&4.55655&81231\\

\bottomrule
\end{tabular}
\end{center}
The constant is sensitive to differentiation and to the location of the endpoints. We use the response formula rather than fitting a logarithm to small masses.

\paragraph{Critical window.}
For the finite test we use rounded values $d_c=.014447$, $L_c=3.4899416$, $a_c=5.252$, $E_c=4.5564$, $\kappa_c=81200$. We sum the frozen weights for $0\le m\le11$ at $t-\delta$ and use $-14\le i\le12$. The root is located by a numerical winding count and real bracketing. Entries are signed log prediction minus log eigenvalue. The five values of $j=n-k$ start at the indicated $j_0$. Bold entries have dominant fillings zero and one for $M=j$ and $j+1$ respectively.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$n$&$j_0$&$j_0$ error&$+1$&$+2$&$+3$&$+4$\\\midrule
100&0& .33463&$-.02335$&\textbf{.00592}&.25360&.06663\\
150&1& .08660& .00703&\textbf{.00583}&.14284&.20198\\
180&2&$-.01327$&\textbf{.00497}&.12254&.01810&.47337\\\bottomrule
\end{tabular}
\end{center}
The full set includes sizeable errors. The transition estimate is asymptotic and these small matrices do not give a uniform rate. Truncating the frozen series here is a numerical choice. The proof instead uses the finite maximization and relative tail bounds of Section~\ref{matching}.

\paragraph{Full constrained energy.}
For a separate test on the lowest 15 levels ($0\le j\le14$), let $\Psi_{ab}$ denote the tabulated numerical approximation to $n^2P((a+b)/n,a/n)$, with $a$ left and $b$ right holes. For each total $M$ we form
\[
 \widehat W_M=(2\pi)^{-M}\sum_{a+b=M}
 \exp(\Psi_{ab})\,g_{\rm L}(a)\G(b),
\]
summing over the available pairs. We find the first 15 positive zeros in increasing order of $\sum_M(-x)^M\widehat W_M$. The three columns give the maximum absolute log error for $g_{\rm L}=\G$, the large-occupation approximation $g_{\rm L}(a)=e^{\zeta'(-1)}a^{-1/12}$ for $a>0$, and $g_{\rm L}=1$, respectively. In every column $g_{\rm L}(0)=1$.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}\toprule
$n$ & Grid cells & Exact $\G$ & Large-occupation approximation & Omitted on left\\\midrule
100&400&.0042&.0043&.1632\\
150&800&.0024&.0030&.1388\\
180&800&.0019&.0035&.1637\\\bottomrule
\end{tabular}
\end{center}
The largest effect comes from including the left normalization at all. Using its exact value gives a smaller further improvement. This finite-size calculation uses the sector structure of Theorems~\ref{secthm} and~\ref{smallthm} on both intervals. It drops the smooth residual factor and uses a truncated table of numerical energies. Theorem~\ref{smallthm} controls ratios at fixed $M$ near contact. It does not give a finite-size bound for this reconstruction across different $M$. The preceding frozen test covers five levels per matrix, so the two maxima refer to different sets of indices.

\paragraph{Scope and use of AI.}
The results address regular fillings and a single isolated quadratic birth on a separated positive interval. They do not cover touching zero, merger of populated bands or simultaneous births. This is a working proof. ChatGPT assisted with derivations, drafting, code and proof checks. Claude supplied numerical data, checked the structure of the sector theorem in the Russian draft, and independently recomputed $\kappa_c$ (80681 versus 81231). Claude also checked the field bounds numerically and tested the regular prediction and the critical window. These checks do not constitute formal verification or peer review.

\end{document}